\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{pgfplots,pgfplotstable}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\,\mathrm d}
\title{Exact Conversion Rates for Bernoulli Streams:\\ A Resolution of the Nacu--Peres Conjecture}
\author{Christopher D. Long}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Nacu and Peres asked in 2005 whether a stream of independent bits of unknown bias $p$ can be converted exactly into independent bits of bias $f(p)$ at the entropy ratio. We show that this is impossible for every integer power $f(p)=p^k$, $k\ge2$, on every nondegenerate compact interior interval. The sharp replacement for twice continuously differentiable targets is the minimum of the entropy ratio and the infimum of the pairwise relative entropy ratios. One deterministic decision tree attains this rate almost surely and uniformly in expected output count. For analytic targets we also prove that the reciprocal is the sharp asymptotic expected input cost for prescribed exact output blocks. With free auxiliary fair bits the expected-cost formula retains only the relative entropy term. A Gaussian type-class allocation, followed by exact correction, proves stream achievability; a local Cauchy integral and nested integer allocation control the mean correction cost for analytic targets.
\end{abstract}
\medskip

\section{Introduction}
A Bernoulli factory transforms independent bits with a common unknown parameter $p$ into exact samples with a prescribed success probability $f(p)$; the rule itself may depend on $f$ and the domain of $p$, but not on $p$. Keane and O'Brien \cite{KO} characterized existence. Nacu and Peres \cite{NP} characterized fast simulation on compact interior intervals by analyticity and, in their Section 8, Question 2, asked whether the asymptotic output rate of an exact stream can approach the entropy ratio $H(p)/H(f(p))$ uniformly in $p$. They specifically suggested the square map. The question is distinct from the existence of a single-output factory, and from smoothness versus tail decay as studied in \cite{HNP}. For constant interior targets the entropy bound is attainable by combining universal fair-bit extraction (Elias \cite{Elias}, Peres \cite{Peres}) with exact generation from fair bits, as already noted by Nacu and Peres.

We answer Question 2 negatively and give a sharp replacement for twice continuously differentiable targets on every nondegenerate compact interior interval. The missing restriction is the preservation of distinguishability between two input parameters: a rule exact at both $p$ and $q$ cannot create more likelihood-ratio information per input than the source supplies. Entropy accounts for randomness; the entire family of relative entropy comparisons accounts for statistical information. A local consequence is the Fisher-information ratio, which was previously obtained for fast single-output factories by Mendo \cite{Mendo} using a sequential Cram\'er--Rao inequality. Our fixed-input-time converse below does not assume a moment or tail condition. For powers the local restriction already disproves the conjecture, while a nonlocal comparison at the upper endpoint gives the sharp rate (Figure~\ref{fig:rates}).

There are two different operational conventions. Theorem~\ref{main} determines the number of outputs by a given input time, including almost-sure convergence and uniform convergence in expectation. Theorem~\ref{mean-main} treats expected inputs to produce a prescribed number of outputs, and gives the reciprocal formula for analytic targets. The latter requires controlling the rare correction events, not merely proving their almost-sure termination. Free auxiliary randomness changes the entropy constraint but not the relative entropy constraint. We also give a direct entropy-recycling construction for affine targets, extending the idea for $p/2$ recorded by Occil \cite{Supp}.

The construction exploits exact allocation of words in binomial type classes, rather than approximation in distribution. The preliminary Gaussian kernel matches the output variance after subtracting the variance already introduced by the input type. A strict information gap gives uniform pointwise domination of the target law, leaving a small positive deficit to correct. For the expected-cost theorem we construct compatible integer counts via a local Cauchy integral and a hypergeometric matching estimate. These are existence results for unrestricted decision trees; finite program descriptions or efficient running time are not asserted for arbitrary real-valued data.

\section{Model and converse bounds}
Let $I=[a,b]\subset(0,1)$ with $a<b$ and $f:I\to(0,1)$ continuous. A deterministic rule fed independent Bernoulli$(p)$ bits must emit an infinite i.i.d.\ Bernoulli$(f(p))$ stream for every $p\in I$. Use the decision-tree model without a computability restriction on the tree. Each word of $n$ inputs determines the entire output prefix already emitted and its length, and a longer input can only append to it. We impose no independence between the time of emission and the output. In the assisted model the auxiliary tape is independent of the entire input, and all emitted prefixes at time $n$ are measurable with respect to the first $n$ input bits and this tape. With free randomness the same convention applies conditional on an independent fair tape. Let $M_n$ count the outputs after reading $n$ inputs. The rate in \cite[Question 2]{NP} is $\lim_n \E_p M_n/n$ when it exists. Write $H$ for binary entropy and $D(x\Vert y)$ for binary relative entropy, with natural logarithms. Set
\[
 R(p)=\min\left\{\frac{H(p)}{H(f(p))},\
 \inf_{q\in I,\ q\ne p}\frac{D(p\Vert q)}{D(f(p)\Vert f(q))}\right\}
\]
with a zero denominator giving infinity.

\begin{theorem}\label{main}
For every such rule, $\limsup_n \E_p M_n/n\le R(p)$. If $f\in C^2(I)$, one deterministic rule has $M_n/n\to R(p)$ almost surely for every $p$ and $\E_p M_n/n\to R(p)$ uniformly on $I$. With independent free fair bits, the relative entropy upper bound still holds.
\end{theorem}

\begin{proof}[Proof of the converse in Theorem~\ref{main}]
A word of $n$ inputs has probability at least $\min(a,1-b)^n$. Its emitted prefix of length $m$ has probability at most $(1-\delta)^m$ for $\delta=\min_I\min(f,1-f)>0$. Since the input cylinder is contained in the event of this output prefix, $M_n\le Bn$ with $B=\log(\min(a,1-b))/\log(1-\delta)$. For any $r>H(p)/H(f(p))$ put $m=\lceil rn\rceil$. On $\{M_n\ge m\}$, the input likelihood is at most the output prefix likelihood. The laws of large numbers for the two negative log likelihoods imply that this event has probability tending to zero.

Next fix $p,q$ with $D'=D(f(p)\Vert f(q))>0$, and take $r>D(p\Vert q)/D'$. With probability tending to one under $p$, the input log likelihood ratio of $p$ against $q$ is at most $n(D(p\Vert q)+\eps)$ and the output log likelihood ratio on the first $m$ outputs is at least $m(D'-\eps)$. Intersect both conditions with $\{M_n\ge m\}$. Call this intersection $E$. It is measurable at input time $n$ because the required output prefix has then been emitted on the event in question. The input test gives
$\PP_p(E)\le e^{n(D(p\Vert q)+\eps)}\PP_q(E)$.
Under $q$, drop both the time restriction and the input test. The event remaining is a test on a fixed length $m$ of the eventual i.i.d.\ output and has probability at most $e^{-m(D'-\eps)}$ by its likelihood ratio. Therefore $\PP_p(E)$ is at most
\[
 \exp\{n(D(p\Vert q)+\eps)-m(D'-\eps)\}.
\]
This tends to zero for sufficiently small $\eps$. The bound $M_n\le Bn$ converts both estimates into expectation bounds. With free independent bits only the relative entropy argument applies; if $f$ is constant there is no finite upper bound on the rate. For the test, include the entire independent fair tape in the sigma field at time $n$. Its law is unchanged between $p$ and $q$. In that case the input likelihood ratio is bounded by $e^{An}$ for fixed $p,q$, and the lower output likelihood test fails with probability at most $e^{-\eta m}$ by Hoeffding's inequality \cite{H}. Thus $\PP_p(M_n\ge m)\le e^{An-mD'/2}+e^{-\eta m}$, which supplies uniform integrability when $m/n$ is large.
\end{proof}

\section{Power counterexamples and exact rates}
At a differentiability point the reciprocal of the rate is at least
$p(1-p) f'(p)^2/[f(p)(1-f(p))]$ by $q\to p$. For $f=p^k$ with integer $k\ge2$, this is
\[
 \frac{k^2p^{k-1}}{1+p+\cdots+p^{k-1}}
 > k p^{k-1}>\frac{H(p^k)}{H(p)}.
\]
Indeed $e^t H(e^{-t})=t+1-\sum_{j\ge1}e^{-jt}/(j(j+1))$ is strictly concave for $t>0$ and vanishes at zero. Apply this to $t=-\log p$ and $kt$. For the example $p^2$ suggested in \cite{NP}, at $p=1/2$ the rate is at most $3/4$ whereas the entropy target exceeds one. The counterexamples survive free fair bits. The local information expression also arises in Mendo's lower bound for fast single-output factories \cite[Theorem 3]{Mendo}. Here it follows from comparisons at two biases for output by a fixed input time, without a tail hypothesis on any individual waiting time.

In fact the exact answer for every integer $k\ge2$ depends only on $p$ and the upper endpoint $b$ of $I$. Namely,
\[
 R(p)=\frac{D(p\Vert b)}{D(p^k\Vert b^k)}\quad(p<b),\qquad
 R(b)=\frac{1+b+\cdots+b^{k-1}}{k^2 b^{k-1}}.
\]
To see this, divide the derivatives in $q$ of $D(p^k\Vert q^k)$ and $D(p\Vert q)$. After cancellation their ratio is
\[
 k\frac{\sum_{i=0}^{k-1}p^{k-1-i}q^i}{\sum_{i=0}^{k-1}q^i}.
\]
It increases strictly with $q$, since this is a weighted mean of a strictly increasing sequence with weights proportional to $q^i$. Equivalently its derivative in $\log q$ is a strictly positive covariance. The divergence ratio is its weighted average between $p$ and $q$ with weight $|q-p|/(q(1-q))$ evaluated at the integration variable. It too increases with $q$ on both sides, continuously across the diagonal. The supremum occurs at $b$ or in the limit there. Theorem~\ref{main} and Theorem~\ref{mean-main} give attainability in their respective conventions.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=.46\textwidth,height=5.1cm,xmin=.1,xmax=.9,ymin=0,
xlabel={$p$},ylabel={bits per toss},title={$f(p)=p^2$},grid=major,
legend style={font=\scriptsize,at={(.98,.98)},anchor=north east},tick label style={font=\scriptsize}]
\pgfplotstableread{
p entropy fisher exact
0.100000000 5.804894047 2.750000000 1.105362203
0.108000000 5.389482058 2.564814815 1.090279068
0.116000000 5.030685255 2.405172414 1.075767704
0.124000000 4.717610419 2.266129032 1.061786942
0.132000000 4.441995032 2.143939394 1.048300383
0.140000000 4.197457701 2.035714286 1.035275610
0.148000000 3.978991188 1.939189189 1.022683572
0.156000000 3.782611089 1.852564103 1.010498086
0.164000000 3.605107109 1.774390244 0.998695443
0.172000000 3.443863588 1.703488372 0.987254072
0.180000000 3.296727779 1.638888889 0.976154276
0.188000000 3.161911670 1.579787234 0.965378002
0.196000000 3.037917792 1.525510204 0.954908652
0.204000000 2.923482446 1.475490196 0.944730917
0.212000000 2.817531740 1.429245283 0.934830643
0.220000000 2.719147203 1.386363636 0.925194707
0.228000000 2.627538613 1.346491228 0.915810916
0.236000000 2.542022340 1.309322034 0.906667917
0.244000000 2.462003933 1.274590164 0.897755115
0.252000000 2.386964019 1.242063492 0.889062608
0.260000000 2.316446795 1.211538462 0.880581123
0.268000000 2.250050580 1.182835821 0.872301962
0.276000000 2.187419994 1.155797101 0.864216954
0.284000000 2.128239471 1.130281690 0.856318412
0.292000000 2.072227819 1.106164384 0.848599096
0.300000000 2.019133660 1.083333333 0.841052173
0.308000000 1.968731573 1.061688312 0.833671192
0.316000000 1.920818819 1.041139241 0.826450053
0.324000000 1.875212555 1.021604938 0.819382980
0.332000000 1.831747446 1.003012048 0.812464502
0.340000000 1.790273615 0.985294118 0.805689426
0.348000000 1.750654868 0.968390805 0.799052824
0.356000000 1.712767173 0.952247191 0.792550010
0.364000000 1.676497319 0.936813187 0.786176529
0.372000000 1.641741764 0.922043011 0.779928138
0.380000000 1.608405619 0.907894737 0.773800793
0.388000000 1.576401758 0.894329897 0.767790640
0.396000000 1.545650041 0.881313131 0.761894000
0.404000000 1.516076621 0.868811881 0.756107359
0.412000000 1.487613340 0.856796117 0.750427359
0.420000000 1.460197185 0.845238095 0.744850790
0.428000000 1.433769810 0.834112150 0.739374578
0.436000000 1.408277110 0.823394495 0.733995781
0.444000000 1.383668843 0.813063063 0.728711580
0.452000000 1.359898283 0.803097345 0.723519272
0.460000000 1.336921921 0.793478261 0.718416264
0.468000000 1.314699187 0.784188034 0.713400068
0.476000000 1.293192205 0.775210084 0.708468293
0.484000000 1.272365571 0.766528926 0.703618645
0.492000000 1.252186153 0.758130081 0.698848915
0.500000000 1.232622907 0.750000000 0.694156982
0.508000000 1.213646714 0.742125984 0.689540803
0.516000000 1.195230231 0.734496124 0.684998412
0.524000000 1.177347754 0.727099237 0.680527915
0.532000000 1.159975097 0.719924812 0.676127489
0.540000000 1.143089474 0.712962963 0.671795375
0.548000000 1.126669403 0.706204380 0.667529878
0.556000000 1.110694604 0.699640288 0.663329361
0.564000000 1.095145919 0.693262411 0.659192246
0.572000000 1.080005230 0.687062937 0.655117011
0.580000000 1.065255385 0.681034483 0.651102183
0.588000000 1.050880132 0.675170068 0.647146340
0.596000000 1.036864059 0.669463087 0.643248109
0.604000000 1.023192534 0.663907285 0.639406162
0.612000000 1.009851653 0.658496732 0.635619214
0.620000000 0.996828191 0.653225806 0.631886024
0.628000000 0.984109558 0.648089172 0.628205389
0.636000000 0.971683754 0.643081761 0.624576146
0.644000000 0.959539331 0.638198758 0.620997168
0.652000000 0.947665356 0.633435583 0.617467364
0.660000000 0.936051378 0.628787879 0.613985679
0.668000000 0.924687391 0.624251497 0.610551088
0.676000000 0.913563808 0.619822485 0.607162599
0.684000000 0.902671431 0.615497076 0.603819250
0.692000000 0.892001422 0.611271676 0.600520109
0.700000000 0.881545276 0.607142857 0.597264273
0.708000000 0.871294801 0.603107345 0.594050863
0.716000000 0.861242085 0.599162011 0.590879029
0.724000000 0.851379481 0.595303867 0.587747946
0.732000000 0.841699578 0.591530055 0.584656813
0.740000000 0.832195181 0.587837838 0.581604852
0.748000000 0.822859285 0.584224599 0.578591310
0.756000000 0.813685054 0.580687831 0.575615454
0.764000000 0.804665797 0.577225131 0.572676573
0.772000000 0.795794944 0.573834197 0.569773978
0.780000000 0.787066014 0.570512821 0.566906999
0.788000000 0.778472597 0.567258883 0.564074986
0.796000000 0.770008313 0.564070352 0.561277308
0.804000000 0.761666786 0.560945274 0.558513354
0.812000000 0.753441602 0.557881773 0.555782530
0.820000000 0.745326269 0.554878049 0.553084259
0.828000000 0.737314163 0.551932367 0.550417985
0.836000000 0.729398471 0.549043062 0.547783166
0.844000000 0.721572120 0.546208531 0.545179278
0.852000000 0.713827690 0.543427230 0.542605816
0.860000000 0.706157310 0.540697674 0.540062289
0.868000000 0.698552519 0.538018433 0.537548226
0.876000000 0.691004099 0.535388128 0.535063171
0.884000000 0.683501850 0.532805430 0.532606688
0.892000000 0.676034294 0.530269058 0.530178357
0.900000000 0.668588275 0.527777778 0.527777778
}\ratedata
\addplot[black,dashed,thick] table[x=p,y=entropy]{\ratedata};\addlegendentry{Entropy}
\addplot[orange!80!black,densely dotted,thick] table[x=p,y=fisher]{\ratedata};\addlegendentry{Local information}
\addplot[blue!75!black,thick] table[x=p,y=exact]{\ratedata};\addlegendentry{Sharp rate}
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}
\begin{axis}[width=.46\textwidth,height=5.1cm,xmin=.1,xmax=.9,ymin=0,
xlabel={$p$},ylabel={bits per toss},title={$f(p)=p^3$},grid=major,
legend style={font=\scriptsize,at={(.98,.98)},anchor=north east},tick label style={font=\scriptsize}]
\pgfplotstableread{
p entropy fisher exact
0.100000000 41.111987507 12.333333333 1.355537840
0.108000000 35.400049358 10.665904588 1.330767623
0.116000000 30.813084965 9.326331087 1.306692658
0.124000000 27.072785121 8.233437392 1.283280361
0.132000000 23.982033744 7.329762269 1.260501525
0.140000000 21.398026278 6.573696145 1.238329681
0.148000000 19.215233353 5.934502070 1.216740614
0.156000000 17.354292594 5.389071517 1.195711997
0.164000000 15.754581964 4.919756759 1.175223101
0.172000000 14.369142735 4.512889850 1.155254568
0.180000000 13.161138914 4.157750343 1.135788231
0.188000000 12.101343527 3.845832705 1.116806970
0.196000000 11.166324771 3.570317923 1.098294589
0.204000000 10.337117767 3.325686702 1.080235722
0.212000000 9.598238713 3.107432459 1.062615752
0.220000000 8.936944104 2.911845730 1.045420740
0.228000000 8.342667731 2.735850347 1.028637368
0.236000000 7.806588302 2.576877653 1.012252892
0.244000000 7.321294118 2.432768969 0.996255100
0.252000000 6.880520680 2.301699281 0.980632270
0.260000000 6.478943626 2.182117028 0.965373143
0.268000000 6.112014048 2.072696220 0.950466894
0.276000000 5.775826541 1.972298070 0.935903104
0.284000000 5.467012761 1.879940047 0.921671739
0.292000000 5.182654994 1.794770751 0.907763131
0.300000000 4.920215552 1.716049383 0.894167957
0.308000000 4.677478759 1.643128877 0.880877224
0.316000000 4.452503028 1.575441970 0.867882250
0.324000000 4.243581067 1.512489627 0.855174656
0.332000000 4.049206679 1.453831390 0.842746348
0.340000000 3.868046923 1.399077278 0.830589505
0.348000000 3.698918685 1.347880976 0.818696570
0.356000000 3.540768865 1.299934071 0.807060235
0.364000000 3.392657557 1.254961156 0.795673436
0.372000000 3.253743721 1.212715664 0.784529341
0.380000000 3.123272929 1.172976300 0.773621338
0.388000000 3.000566851 1.135543983 0.762943033
0.396000000 2.885014200 1.100239205 0.752488235
0.404000000 2.776062913 1.066899759 0.742250955
0.412000000 2.673213376 1.035378766 0.732225392
0.420000000 2.576012543 1.005542958 0.722405929
0.428000000 2.484048800 0.977271183 0.712787130
0.436000000 2.396947493 0.950453104 0.703363727
0.444000000 2.314366998 0.924988051 0.694130617
0.452000000 2.235995277 0.900784017 0.685082857
0.460000000 2.161546847 0.877756774 0.676215658
0.468000000 2.090760099 0.855829092 0.667524376
0.476000000 2.023394939 0.834930050 0.659004514
0.484000000 1.959230683 0.814994422 0.650651709
0.492000000 1.898064204 0.795962133 0.642461734
0.500000000 1.839708267 0.777777778 0.634430490
0.508000000 1.783990060 0.760390187 0.626554000
0.516000000 1.730749867 0.743752045 0.618828409
0.524000000 1.679839895 0.727819539 0.611249977
0.532000000 1.631123211 0.712552057 0.603815076
0.540000000 1.584472794 0.697911904 0.596520187
0.548000000 1.539770679 0.683864055 0.589361894
0.556000000 1.496907189 0.670375929 0.582336882
0.564000000 1.455780238 0.657417188 0.575441935
0.572000000 1.416294704 0.644959547 0.568673931
0.580000000 1.378361863 0.632976615 0.562029839
0.588000000 1.341898869 0.621443740 0.555506715
0.596000000 1.306828290 0.610337873 0.549101702
0.604000000 1.273077681 0.599637443 0.542812026
0.612000000 1.240579198 0.589322245 0.536634992
0.620000000 1.209269246 0.579373338 0.530567983
0.628000000 1.179088153 0.569772945 0.524608455
0.636000000 1.149979881 0.560504375 0.518753938
0.644000000 1.121891751 0.551551938 0.513002033
0.652000000 1.094774201 0.542900874 0.507350408
0.660000000 1.068580553 0.534537292 0.501796797
0.668000000 1.043266811 0.526448102 0.496338997
0.676000000 1.018791464 0.518620963 0.490974867
0.684000000 0.995115311 0.511044234 0.485702327
0.692000000 0.972201296 0.503706921 0.480519355
0.700000000 0.950014360 0.496598639 0.475423984
0.708000000 0.928521293 0.489709570 0.470414302
0.716000000 0.907690610 0.483030423 0.465488451
0.724000000 0.887492428 0.476552405 0.460644624
0.732000000 0.867898348 0.470267186 0.455881063
0.740000000 0.848881351 0.464166870 0.451196059
0.748000000 0.830415697 0.458243968 0.446587952
0.756000000 0.812476830 0.452491376 0.442055124
0.764000000 0.795041281 0.446902345 0.437596006
0.772000000 0.778086590 0.441470465 0.433209070
0.780000000 0.761591213 0.436189641 0.428892830
0.788000000 0.745534441 0.431054080 0.424645841
0.796000000 0.729896322 0.426058265 0.420466701
0.804000000 0.714657571 0.421196945 0.416354045
0.812000000 0.699799494 0.416465120 0.412306547
0.820000000 0.685303890 0.411858021 0.408322919
0.828000000 0.671152969 0.407371104 0.404401910
0.836000000 0.657329242 0.403000033 0.400542305
0.844000000 0.643815412 0.398740669 0.396742927
0.852000000 0.630594243 0.394589061 0.393002632
0.860000000 0.617648414 0.390541434 0.389320312
0.868000000 0.604960332 0.386594180 0.385694898
0.876000000 0.592511912 0.382743850 0.382125352
0.884000000 0.580284296 0.378987144 0.378610675
0.892000000 0.568257485 0.375320906 0.375149903
0.900000000 0.556409854 0.371742112 0.371742112
}\ratedata
\addplot[black,dashed,thick] table[x=p,y=entropy]{\ratedata};\addlegendentry{Entropy}
\addplot[orange!80!black,densely dotted,thick] table[x=p,y=fisher]{\ratedata};\addlegendentry{Local information}
\addplot[blue!75!black,thick] table[x=p,y=exact]{\ratedata};\addlegendentry{Sharp rate}
\end{axis}
\end{tikzpicture}
\caption{Entropy prediction, local Fisher-information upper bound, and sharp deterministic stream rate on $I=[0.1,0.9]$ for the square and cube maps. The nonlocal relative entropy comparison is strictly stronger than the local bound for $p<0.9$. Curves are illustrations evaluated from the formulas, not proof certificates.}
\label{fig:rates}
\end{figure}

\section{Achievability for twice continuously differentiable targets}
\subsection{A finite block with a small probability of correction}
In the rest of the rate proof let $f\in C^2(I)$ and extend it as a $C^2$ function with values in $(0,1)$ to a slightly larger compact interior interval $I'$. The function
\[
 B(x,p)=D(f(x)\Vert f(p))/D(x\Vert p)
\]
extends continuously across the diagonal with value $x(1-x)f'(x)^2/[f(x)(1-f(x))]$. This follows by Taylor expansion, including at zeros of $f'$. Thus $1/R$ is the maximum of the continuous function $H(f(x))/H(x)$ and $\max_{p\in I}B(x,p)$ on $I$ and extends continuously to $I'$. In particular $R$ has a positive minimum.

\begin{lemma}\label{block}
Fix $0<\eps<\frac12\min_I R$. For a pilot value $s\in I$ put $m=\lfloor n(R(s)-\eps)\rfloor$, $r=m/n$. For all sufficiently large $n$ an exact deterministic rule for $m$ output bits reads $n$ fresh input bits and, on a failure event only, reads further bits for an almost surely finite correction. There is a $\delta>0$ independent of $s$ such that if $|s-p|<\delta$ the probability of failure is $O(n^{-1/4})$ uniformly. The output block has the desired product law for \emph{all} $p\in I$ and every fixed $s$.
\end{lemma}
\begin{proof}
For sufficiently small $\delta>0$, when $|x-s|\le2\delta$ and $p\in I$ we have $x\in I'$ and, with some fixed $\eta>0$,
\begin{equation}
 H(x)-r H(f(x))\ge\eta,\qquad
 rD(f(x)\Vert f(p))\le(1-\eta)D(x\Vert p).
 \label{stream-slack}
\end{equation}
These inequalities follow by compactness and the strict slack at $x=s$. In particular the variance
\[
 V(x)=r f(x)(1-f(x))-r^2 f'(x)^2 x(1-x)
\]
is bounded below by a positive constant, using the diagonal comparison at $s$ and uniform continuity. We can require this variance conclusion for $|x-s|\le3\delta$ by decreasing $\delta$. In detail, $V(s)=r f(s)(1-f(s))(1-r B(s,s))$ and $1-rB(s,s)\ge \eps/\max_I R$ for $r\le R(s)-\eps$. Constants throughout may depend on $\eps$.

Write $x=k/n$ for the observed input proportion. Use only $|x-s|\le2\delta$. For output count $l$ assign preliminary weights
\[
 K_x(l)=\frac{\exp(-(l-mf(x))^2/(2nV(x)))}{\sqrt{2\pi nV(x)}}\,
 \mathbf 1_{\{|l-mf(x)|\le\sqrt n\log n\}},
\]
and zero for unused input types. Write $b_{N,y}(i)=\binom Ni y^i(1-y)^{N-i}$. We claim the uniform, pointwise domination
\begin{equation}
 \sum_k b_{n,p}(k)K_{k/n}(l)
 \le (1+O(n^{-1/2}\log^3 n)) b_{m,f(p)}(l).
 \label{stream-domination}
\end{equation}
For the terms with $|x-p|>A\log n/\sqrt n$, write $y=l/m$ and $h=x-p$. On the support, $|y-f(x)|\le C\log n/\sqrt n$. Taylor expansion in the first argument on compact interior intervals gives
\[
 mD(y\Vert f(p))\le mD(f(x)\Vert f(p))
       + C_1\sqrt n |h|\log n+C_2\log^2 n .
\]
By \eqref{stream-slack} and $D(x\Vert p)\ge2h^2$, choose $A$ large to leave a gap of at least $\eta n h^2$ below $nD(x\Vert p)$. The elementary binomial type bounds, between $e^{-ND}$ and $e^{-ND}/(N+1)$, make the sum of all these ratios smaller than any inverse power of $n$.

If there is a remaining nonzero term, $z=(l-mf(p))/\sqrt n=O(\log n)$ and $p$ is within $2\delta+o(1)$ of $s$. Use $t=(k-np)/\sqrt n$ and $\phi_v(u)=e^{-u^2/(2v)}/\sqrt{2\pi v}$. Stirling's formula with the cubic Taylor remainder gives, uniformly on these ranges,
\begin{align*}
 b_{n,p}(k)&=n^{-1/2}\phi_{p(1-p)}(t)(1+O(e_n)),\\
 b_{m,f(p)}(l)&=n^{-1/2}\phi_{r f(p)(1-f(p))}(z)(1+O(e_n)),\\
 K_x(l)&\le n^{-1/2}\phi_{V(p)}(z-r f'(p)t)(1+O(e_n)),
 \qquad e_n=n^{-1/2}\log^3 n .
\end{align*}
The last inequality uses $V(x)=V(p)+O(|x-p|)$ and the quadratic Taylor remainder of $f$. The product of the two numerator densities, as a function of $t$, is exactly the denominator density times a normal density of variance bounded above and away from zero. This is Gaussian convolution since $V(p)+r^2 f'(p)^2p(1-p)=rf(p)(1-f(p))$. Extend the numerator sum of densities to the full translated lattice. The sum of the remaining normal density times its mesh $n^{-1/2}$ is $1+O(n^{-1/2})$ uniformly in its mean, by bounded total variation. This proves \eqref{stream-domination} with relative error even for small probabilities.

For each weight-$l$ output word assign
\[
 \left\lfloor (1-n^{-1/4})\binom nk K_x(l)/\binom ml\right\rfloor
\]
distinct weight-$k$ input words. These assignments fit since $\sum_l K_x(l)=1+O(n^{-1/2})$ for used types, by the same lattice bound and the Gaussian tail. The total rounding loss conditional on a used type is exponentially small. Indeed $\binom ml/\binom nk\le(n+1)\exp\{mH(l/m)-nH(x)\}$ and \eqref{stream-slack} gives a linear gap in the exponent on the support. For $|s-p|<\delta$ the chance of an unused type is exponentially small, giving the claimed failure bound.

By \eqref{stream-domination} each word has strictly positive deficit from its target probability for all $p\in I$. In detail, for each output word $y$ let $a_y(p)$ be the probability of a first-stage assignment to $y$ and let $d_y(p)=\PP_{f(p)}(Y^m=y)-a_y(p)$, using the product law for $Y^m$. The factor $(1-n^{-1/4})(1+O(n^{-1/2}\log^3 n))$ is strictly below one for large $n$. Thus every $d_y$ is positive, and $u(p)=\sum_y d_y(p)$ is exactly the probability of no assignment. On this event generate the word with probabilities proportional to these deficits using fresh bits. The total probability of $y$ is $a_y+u(d_y/u)$, as required. For each fixed block and pilot the deficits are continuous and strictly positive on $I$. Sequential binary choices among the words have continuous probabilities bounded away from zero and one. Thus the Keane--O'Brien theorem \cite{KO} gives an almost surely finite deterministic correction. The full distribution is exact, as claimed.
\end{proof}

\subsection{Scheduling the blocks}
For fixed $\eps$ use $n_j=j^8$ input bits in block $j$ after a pilot of $\lceil\sqrt{n_j}\rceil$ fresh inputs, with empirical proportion projected onto $I$. The chance of pilot error at least $\delta$ is summable uniformly in $p$, as is the unconditional probability of a correction. To reach the exact limit, use $\eps_j\downarrow0$ sufficiently slowly. Explicitly, for each successive fixed $\eps=1/h$ with $h$ large, choose an increasing starting index beyond which the estimates in Lemma~\ref{block} hold and the probability of correction is at most $j^{-3/2}$ uniformly. This is possible since for each such $\eps$ the bound is $O_\eps(j^{-2})$. Begin with any finite prefix of ordinary exact simulations.

The block length in outputs is determined by the pilot. Conditional on the past and on that pilot the emitted block has the required product law. For any fixed number of blocks, the strong Markov property of the i.i.d. input at the finite stopping times factors the joint law of the pilots and emitted words into the product of the pilot laws and the conditional product laws of the corresponding blocks. The pilot lengths are prescribed independently of earlier observations; the output lengths may depend on the corresponding pilot. Given these pilots the lengths are fixed. Take enough blocks to cover any prescribed finite output prefix, using that each block emits at least one bit. Its conditional product law is the same for all pilot values. This proves the i.i.d.\ claim without conditioning on how many corrections occurred. By Borel--Cantelli only finitely many corrections occur almost surely. Each is almost surely finite. The pilot errors tend to zero, the pilot cost has vanishing relative size, and $n_j/\sum_{i<j}n_i\to0$. Thus $M_n/n\to R(p)$ almost surely even between block completions.

For uniformity, all sufficiently late pilot deviations by a fixed tolerance and all sufficiently late corrections together have arbitrarily small probability uniformly, by the summable bounds. A fixed finite number of initial blocks has uniformly tight completion time. For a fixed finite collection of deterministic blocks, the event that all those blocks have finished by input time $n$ is a union of finitely many input cylinders. Its probability is continuous in $p$, increases to one, and converges uniformly by Dini's theorem. For clarity, write $S_j=\sum_{i\le j}i^8$. On the event of a bounded initial completion time, no late corrections and all late pilot errors at most $\tau$, the time to finish block $j$ equals $S_j+o(S_j)$ and the output count differs from $R(p)S_j$ by at most $\omega_R(\tau) S_j+o(S_j)$ uniformly, where $\omega_R$ is a modulus of continuity. The errors include $\sum_{i\le j}\eps_i i^8=o(S_j)$ and pilot costs $O(j^5)$. Squeezing between consecutive boundaries and then taking $\tau$ small gives uniform convergence in probability. The deterministic bound $M_n\le Bn$ gives uniform convergence in expectation. This completes Theorem~\ref{main}.

\section{Expected input cost for prescribed output blocks}
Let $I=[a,b]\subset(0,1)$ be nondegenerate. Assume $f$ is real analytic on a neighborhood of $I$ with $0<f<1$ on $I$. We prescribe the output count $m$ in advance. This differs from counting the outputs emitted by a fixed input time as in Nacu and Peres \cite[Question 2]{NP}. Write $H$ for binary entropy and $D$ for binary relative entropy, with natural logarithms. Put
\[
 A(p)=\max\left\{\frac{H(f(p))}{H(p)},\
 \sup_{q\in I,\ q\ne p}\frac{D(f(p)\Vert f(q))}{D(p\Vert q)}\right\},
 \qquad R=1/A .
\]
The quotient extends continuously to the diagonal with value $p(1-p)f'(p)^2/[f(p)(1-f(p))]$. Thus $R$ is positive and continuous.

\begin{theorem}\label{mean-main}
For every $m$, a deterministic decision tree can produce an exact block of $m$ independent bits of bias $f(p)$ from independent bits of unknown bias $p$, for all $p\in I$. The trees may be chosen so that their input lengths $T_m$ satisfy
\[
 \frac{\E_p T_m}{m}\longrightarrow A(p)
 \quad\text{uniformly on }I.
\]
Every such tree has $\E_p T_m/m\ge A(p)$.
\end{theorem}

To prove the lower bound, assume $\E_p T_m<\infty$. The probability of a stopped input word under $p$ is the product of its bit probabilities. Summing the bounded negative log probability increments up to $T_m$ gives entropy $\E_p T_m\, H(p)$ by Wald's identity. Summing log likelihood ratio increments against $q$ similarly gives relative entropy $\E_p T_m\, D(p\Vert q)$. Applying the output map cannot increase either quantity (the entropy and relative entropy data-processing inequalities; see \cite[Chapter 2]{CT}), and the corresponding output quantities are $m H(f(p))$ and $m D(f(p)\Vert f(q))$.

Our trees may have unrestricted descriptions. The proof below gives a fixed-output variant of the preliminary assignments in the preceding stream construction, followed by a separate construction of the correction.

\subsection{Preliminary assignments}

Fix $0<\eps<\min_I R/2$. For a pilot value $s\in I$ let
\[
 n=\left\lceil\frac{m}{R(s)-\eps}\right\rceil,\qquad r=m/n.
\]
Thus $m\asymp n$ uniformly. All estimates below hold for sufficiently large $m$, uniformly in the pilot. Constants can depend on $f,I,\eps$. Write $v(x)=x(1-x)$, $F(x)=f(x)(1-f(x))$ and
\[
 V(x)=r F(x)-r^2 f'(x)^2 v(x).
\]
Choose compact interior intervals $I\subset\operatorname{int} J_0\subset J_0\subset\operatorname{int} J$ with $f$ analytic and strictly interior on a neighborhood of $J$. By shrinking the enlargements and choosing $\delta,\eta>0$ small, we have, for all $|u-s|\le 3\delta$ and $x\in J$,
\begin{equation}\label{slack}
 H(u)-rH(f(u))\ge\eta,\quad
 rD(f(u)\Vert f(x))\le(1-\eta)D(u\Vert x),\quad
 V(u)\ge\eta .
\end{equation}
Indeed at $u=s$, $x\in I$ the entropy and continuous divergence-ratio tests have uniform strict slack for $r=R(s)-\eps$. This also gives a positive variance there. Uniform continuity and $r=R(s)-\eps+O(m^{-1})$ yield the assertion. Take the $3\delta$ neighborhoods inside $J$.

For $u=k/n$ with $|u-s|\le 2\delta$ define
\[
 K_u(l)=n^{-1/2}\phi_{V(u)}\left(\frac{l-mf(u)}{\sqrt n}\right)
 \mathbf 1_{\{|l-mf(u)|\le\sqrt n\log n\}},
 \qquad
 \phi_w(t)=\frac{e^{-t^2/(2w)}}{\sqrt{2\pi w}}.
\]
Use zero for all other types. At depth $n$, for each output word of weight $l$ designate
\[
 \left\lfloor (1-n^{-1/4})\binom nk K_u(l)/\binom ml\right\rfloor
\]
input words of weight $k$ as decided for that output. The assignments fit, since for used types $\sum_l K_u(l)=1+O(n^{-1/2})$ by the Gaussian tail and a Riemann sum bound by mesh times total variation. The rounding loss as a fraction of a used type is exponentially small, by
\[
 \frac{\binom ml}{\binom nk}\le(n+1)
 \exp\{mH(l/m)-nH(u)\}
\]
and the entropy slack on the support of $K_u$. Consequently the probability of remaining undecided is $O(n^{-1/4})$ for $|s-p|\le\delta$, using the binomial concentration inequality.

\subsection{Local coefficients at later depths}

For $0\le l\le m$ let
\[
 B_l(x)=\binom ml f(x)^l(1-f(x))^{m-l}.
\]
Write $N_0=\lceil n^{9/8}\rceil$. For every integer $N\ge N_0$ and $x=k/N\in J$ define real numbers
\begin{equation}\label{arc}
 C_{N,k,l}=\frac{1}{2\pi b_{N,x}(k)}
 \int_{-\tau}^\tau (1-x+xe^{i\theta})^N e^{-ik\theta}
 B_l\left(\frac{xe^{i\theta}}{1-x+xe^{i\theta}}\right)\dd\theta ,
\end{equation}
where $b_{N,x}(k)=\binom Nk x^k(1-x)^{N-k}$. A fixed small $\tau>0$ works throughout. The analytic continuation of $f$ exists on a complex neighborhood of $J$, and the arguments above stay in it. Reality follows by conjugation.

\begin{lemma}\label{arcest}
There are constants $c,C>0$ such that uniformly in the displayed ranges, with $\Delta=l-mf(x)$,
\begin{align}
 \sum_l C_{N,k,l}&=1+O(e^{-cN}),\label{rows}\\
 C_{N,k,l}&\ge c B_l(x)\exp(-C\Delta^2/N),\label{lower}\\
 C_{N,k,l}&=(1-x)C_{N-1,k,l}+xC_{N-1,k-1,l}
       +O(e^{-cN})\label{elevation}
\end{align}
where \eqref{elevation} is used when both preceding fractions are in $J$ and $N>N_0$. For each fixed $m$ the coefficients tend uniformly to $B_l(k/N)$ as $N\to\infty$. Moreover at $N=N_0$, if $|\Delta|\le B\sqrt n\log n$ for a fixed $B$, then
\begin{equation}\label{normal}
 C_{N,k,l}=n^{-1/2}\phi_{W(x)}(\Delta/\sqrt n)
 (1+O(n^{-1/2}\log^3 n)),\qquad
 W(x)=rF(x)-\frac{n}{N}r^2 f'(x)^2 v(x).
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{rows}, sum $B_l$ to one and complete the arc to the full circle. The discarded part is exponentially small since $|1-x+xe^{i\theta}|<1$ uniformly for $\tau\le|\theta|\le\pi$ and $b_{N,x}(k)\asymp N^{-1/2}$. For \eqref{elevation}, multiplying by $\binom Nk$ converts the integral into
\[
 \frac{1}{2\pi i}\int (1+z)^N B_l(z/(1+z))z^{-k}\frac{\dd z}{z},
 \qquad z=\frac{x}{1-x} e^{i\theta},\quad |\theta|\le\tau .
\]
Use this same radius in both preceding integrals. Their unnormalized integrands add exactly. Changing the previous radii to the common radius incurs only the two short end segments by Cauchy's theorem. The log radii differ by $O(1/N)$, so at angles $\pm\tau$ the normalized integrands are bounded by $O(\sqrt N)\exp(-c_1N+C_1m)$ for constants $c_1,C_1>0$. Here $|B_l|$ on the neighborhood is at most exponential in $m$, and the changes in radial powers contribute bounded factors. Since $m/N=o(1)$ uniformly as $m\to\infty$, this proves \eqref{elevation}.

We give the details of the saddle estimate. For complex $h$ close to zero put
\[
 Z(h)=\frac{xe^h}{1-x+xe^h},\qquad
 P(h)=N\bigl(\log(1-x+xe^h)-xh\bigr)
       +\log\frac{B_l(Z(h))}{B_l(x)} .
\]
Take the analytic logarithms real on the real segment, using the two nonzero factors of $B_l$ separately. On a fixed small disk the derivatives of the second term up to order three are $O(m)$. Put $a_x=v(x) f'(x)/F(x)$. At zero we have
\[
 P(0)=0,\qquad P'(0)=a_x\Delta,\qquad
 P''(0)=Nv(x)-m a_x^2 F(x)+O(|\Delta|).
\]
On a fixed short real interval $P''\asymp N$ and $|P'''|\le C N$ on the disk. Hence $P'(\sigma)=0$ has a unique nearby real solution with $|\sigma|\le C|\Delta|/N$, and $-C\Delta^2/N\le P(\sigma)\le0$.

Shift the path $h=i\theta$ to $\sigma+i\theta$. At both ends the connecting segments have integrand $e^{P(h)}$ of modulus $O(e^{-c_2N})$ since $\sigma=o(1)$, $m=o(N)$ and the angular loss is strictly positive. After the shift, for a sufficiently small fixed $\tau$,
\[
 \operatorname{Re}\bigl(P(\sigma+i\theta)-P(\sigma)\bigr)
 \le -c_3N\theta^2 \quad (|\theta|\le\tau).
\]
This follows by Taylor expansion with the uniform third derivative bound. On $|\theta|\le N^{-1/2}\log N$ the exponent differs from its Gaussian quadratic by $O(N^{-1/2}\log^3 N)$. The complement contributes a superpolynomially small relative error, and the end-segment loss is also negligible as $\Delta^2/N=o(N)$. Indeed, $m/N=O(n^{-1/8})$ already at the first such depth, so $|\sigma|=O(n^{-1/8})$ and $\Delta^2/N\le m^2/N=o(N)$ also for $l=0,m$. The leading integral before normalization is $e^{P(\sigma)}\sqrt{2\pi/P''(\sigma)}$. Stirling's formula for $b_{N,x}(k)$ gives
\begin{equation}\label{saddle}
 C_{N,k,l}=B_l(x)\sqrt{\frac{Nv(x)}{P''(\sigma)}}\,
 e^{P(\sigma)}(1+O(N^{-1/2}\log^3 N)).
\end{equation}
This proves \eqref{lower} and convergence for fixed $m$.

For the central range put $D_0=Nv(x)-m a_x^2 F(x)\asymp N$. Taylor expansion gives
\[
 \sigma=-a_x\Delta/D_0+O(\Delta^2/N^2),\quad
 P(\sigma)=-a_x^2\Delta^2/(2D_0)+O(|\Delta|^3/N^2),\quad
 P''(\sigma)=D_0+O(|\Delta|).
\]
Since $D_0/(Nv)=W/(rF)$ and $1/(nW)=1/(mF)+a_x^2/D_0$, applying Stirling's central expansion to $B_l(x)$ in \eqref{saddle} gives \eqref{normal}. All errors there are relative, bounded by $O(n^{-1/2}\log^3 n)$.
\end{proof}

\subsection{Matching the first assignments}

Let $N=N_0$, $x=k/N\in J_0$. Denote by $U$ the number of successes in a sample of $n$ taken without replacement from $N$ positions containing $k$ successes. The normalized cumulative fraction already decided at this type for each word of weight $l$ is at most
\[
 \frac{1-n^{-1/4}}{\binom ml}\E K_{U/n}(l).
\]
Indeed, this is degree elevation of the preliminary assignments, with floors dropped.

\begin{lemma}\label{match}
Uniformly in the pilot, $x\in J_0$ and $l$,
\[
 \E K_{U/n}(l)\le (1+O(n^{-1/2}\log^3 n)) C_{N,k,l}.
\]
\end{lemma}
\begin{proof}
The exact probability at $U=i$ is
\[
 b_{n,x}(i)\frac{b_{N-n,x}(k-i)}{b_{N,x}(k)}\le C b_{n,x}(i),
\]
since the largest mass of the numerator binomial is $O((N-n)^{-1/2})$ and the denominator is of order $N^{-1/2}$. Consider first terms with $u=i/n$ satisfying $|u-x|>A\log n/\sqrt n$, where $A$ is a sufficiently large constant. For a nonzero term $|l/m-f(u)|\le C\log n/\sqrt n$. Using \eqref{slack} and Taylor expansion of the divergence in its first argument gives
\begin{align*}
 mD(l/m\Vert f(x))
 &\le (1-\eta)nD(u\Vert x)+C_2\sqrt n |u-x|\log n+C_3\log^2 n\\
 &\le nD(u\Vert x)-\eta n |u-x|^2.
\end{align*}
Here $D(u\Vert x)\ge2|u-x|^2$ and all arguments lie in compact interior intervals. Furthermore $|\Delta|\le C n|u-x|$ in this range, so the extra exponent $C\Delta^2/N$ in \eqref{lower} is $o(n|u-x|^2)$. Binomial type bounds
\[
 (m+1)^{-1}e^{-mD(l/m\Vert f(x))}\le B_l(x),
 \qquad b_{n,x}(i)\le e^{-nD(u\Vert x)}
\]
show that all these terms together are smaller than any inverse power of $n$ times $C_{N,k,l}$.

If a nonzero term remains, $x$ is within $3\delta$ of $s$ and $z=\Delta/\sqrt n=O(\log n)$. Write $t=(i-nx)/\sqrt n$, $e_n=n^{-1/2}\log^3 n$, and $v_*=v(x)(1-n/N)$. Stirling expansion in each of the three binomial masses gives
\[
 \PP(U=i)=n^{-1/2}\phi_{v_*}(t)(1+O(e_n)).
\]
Here $v_*$ is a Gaussian approximation. The exact variance of $t$ is $v(x)(N-n)/(N-1)$, so its ratio to $v_*$ is $N/(N-1)$. In fact the exponents from the two numerator masses add to $-t^2/(2v_*)$, and their cubic remainders are $O(e_n)$. Taylor expanding $f,V$ on the used types gives
\[
 K_u(l)\le n^{-1/2}\phi_{V(x)}(z-rf'(x)t)(1+O(e_n)).
\]
The two Gaussian factors have product $\phi_{W(x)}(z)$ times a probability density in $t$ of a normal law, since
\[
 V(x)+r^2 f'(x)^2 v_*=W(x).
\]
In particular the loss $(n/N)r^2 f'(x)^2v(x)$ in $W$ must be kept, since $n/N$ has order $n^{-1/8}$, greater than the $n^{-1/4}$ slack. The conditional normal variance $v_*V(x)/W(x)$ is bounded above and away from zero by \eqref{slack} and compactness. Extending its sum to the full translated lattice with mesh $n^{-1/2}$ costs a factor at most $1+O(n^{-1/2})$ by bounded total variation. Comparing with \eqref{normal} proves the lemma.
\end{proof}

\subsection{Nested integer decisions and their cost}

Take $N_j=2^j N_0$, $j\ge 0$. Inside $J_0$, choose decreasing closed intervals $J_j$ with both edges receding by $\lambda/(j+1)^2$ at step $j\ge1$, with $\lambda>0$ small enough that $I$ is strictly interior to the limiting interval. At depth $N_j$ and type $x=k/N_j\in J_j$, set the cumulative count for each output word of weight $l$ to
\begin{equation}\label{floor}
 \left\lfloor\binom{N_j}k
 \frac{(1-\beta_j)C_{N_j,k,l}}{\binom ml}\right\rfloor,
 \qquad \beta_j=\exp\{-\gamma N_j/(j+10)^4\}.
\end{equation}
The positive constant $\gamma$ will be chosen small. Each depth and every interval in this construction is determined by the initial pilot and the prescribed output size, independently of how the first assignments turn out. At all other types retain only the previously decided words and their descendants. By \eqref{rows} and positivity, \eqref{floor} fits into each type for sufficiently small $\gamma$ and large $m$. Lemma~\ref{match} and $(1-n^{-1/4})(1+O(n^{-1/2}\log^3 n))<1-\beta_0$ show that the counts dominate the integer numbers already decided at the initial comparison $N_0$.

We verify compatibility at subsequent depths. Given type $k$ at $N_j$, $j\ge1$, let $K_h$ be the success count in the first $h$ positions of a uniformly random ordering, $N_{j-1}\le h\le N_j$. Conditional on $K_h$, the fraction of the preceding level contributed by $K_h-1$ is $K_h/h$, with the remainder contributed by $K_h$. Degree elevation through all intervening levels therefore takes conditional expectations along this reverse process. For $x\in J_j$, the probability that any $K_h/h$ exits $J_{j-1}$ is at most
\[
 2N_j\exp\{-2N_{j-1}\lambda^2/(j+1)^4\}
 \le \exp\{-c_4 N_j/(j+1)^4\},
\]
by Hoeffding's inequality for sampling without replacement \cite{H}. This estimate holds uniformly for large $m$, since $N_j$ doubles. Stop the reverse process at the first such exit or at $N_{j-1}$. Both possible predecessor fractions at a step before stopping lie in $J$, for the fixed positive gap between $J_0$ and the boundary of $J$. Thus \eqref{elevation} telescopes up to the stopping time with a total error $O(N_j e^{-c N_{j-1}})$. On an exit the actual fraction of ancestors assigned to any particular output is at most one. Since the coefficients at the stopping type are nonnegative, the elevated fraction previously assigned to a particular word of weight $l$ is at most
\[
 (1-\beta_{j-1})\frac{C_{N_j,k,l}}{\binom ml}
 +O\bigl(\exp\{-c_5 N_j/(j+1)^4\}\bigr)
\]
for some $c_5>0$. This uses \eqref{floor} without floors on nonexit paths. Indeed, revealing the removed suffix one letter at a time leaves a uniformly ordered prefix with the remaining count, and the decision to stop revealing letters depends only on this information. At an exit the bounded ancestor contribution is charged to the probability of exit, even if the old assignments outside $J_{j-1}$ do not satisfy the arc formula.

By \eqref{lower} and compactness, $C_{N_j,k,l}/\binom ml\ge e^{-C_6 n}$ uniformly. Also $\beta_j\le\beta_{j-1}/2$ for large $m$, since the ratio of the successive exponents in their definition is $2((j+9)/(j+10))^4$ uniformly greater than one. Choose $\gamma$ small relative to $c_5$ and the constant in \eqref{rows}. The available margin
\[
 (\beta_{j-1}-\beta_j)e^{-C_6 n}
 \ge \tfrac12\exp\{-\gamma N_{j-1}/(j+9)^4-C_6 n\}
\]
dominates the error uniformly in $j$, since $\inf_{j\ge1}N_j/(n(j+1)^4)\to\infty$. Thus the unrounded targets dominate all previously decided fractions. The inherited numbers are integers, so flooring preserves the domination. Assigning the required additional undecided inputs within each type realizes all prescriptions by a deterministic tree.

For $p\in I$, the probability of a type outside $J_j$ at depth $N_j$ is exponentially small in $N_j$. Inside $J_j$ the row sum estimate and the total loss from flooring, at most $2^m/\binom{N_j}k\le e^{-c_7 N_j}$, give
\[
 \sup_{p\in I}\PP_p(\text{undecided at depth }N_j)\le C\beta_j+C e^{-c_9 N_j}.
\]
Here $c_9>0$ can be chosen below the rates for excursions, row errors and rounding. This bound concerns the construction at a fixed pilot with fresh input, uniformly over the possible choices of the pilot. Consequently the procedure stops almost surely. For fixed $m$, the cumulative probabilities for each word converge to $f(p)^l(1-f(p))^{m-l}$ by Lemma~\ref{arcest}, concentration of $k/N_j$ at $p$, continuity and the vanishing total rounding loss. This proves exactness for every pilot value.

Finally, take $\lceil\sqrt m\rceil$ independent pilot tosses, projecting the observed proportion onto $I$ to obtain $s$. Use fresh bits in all subsequent decisions. The pilot error probability for tolerance $\delta$ is exponentially small in $\sqrt m$. Hence the total probability of continuing past $n$ is $O(m^{-1/4})$. The extra expected tosses through $N_0$ are $O(m^{9/8-1/4})=o(m)$. Thereafter they are bounded by
\[
 C\sum_{j\ge0}N_{j+1}(\beta_j+e^{-c_9N_j})=o(1),
\]
uniformly in $s$, since $2^j/(j+10)^4\ge c_8 2^{j/2}$ for a constant $c_8>0$. The pilot itself costs $o(m)$. Uniform continuity and the uniform concentration of the pilot give
\[
 \frac{\E_p T_m}{m}\le \frac{1}{R(p)-\eps}+o(1)
\]
uniformly in $p$. Let $\eps$ decrease to zero sufficiently slowly, choosing successive thresholds in $m$ for the preceding uniform estimates. Any smaller block size before the first threshold can be handled by taking a prefix of a sufficiently large exact block. This proves Theorem~\ref{mean-main}.

\paragraph{One stream.}
One may concatenate independent blocks of all successive positive output sizes. Expectations add at block boundaries and the next block's mean cost is negligible relative to the cumulative output length. Squeezing between these boundaries gives the same uniform limit for the expected waiting time of each successive output prefix.

\section{Free auxiliary randomness}

When only biased tosses are charged and the machine has independent fair bits, the corresponding optimal expected-cost limit for analytic $f$ is
\[
 A_{\rm fair}(p)=\sup_{q\in I,\ q\ne p}
             \frac{D(f(p)\Vert f(q))}{D(p\Vert q)}.
\]
Indeed, the likelihood ratio of the joint stopped input and external fair randomness is still the product of the likelihood ratios of the biased tosses. For finite expected cost, condition on the entire external tape. For almost every tape the conditional expected cost is finite under $p$ and the algorithm terminates almost surely under both $p$ and $q$. Integrating Wald's identity gives the relative entropy of the joint observation of tape and stopped input word, since the tape has the same law under both parameters. Apply data processing to this joint observation. The output law need only be exact after averaging over the tape. This gives the lower bound by relative entropy. Constant targets use no biased tosses.

For nonconstant $f$ the new function $A_{\rm fair}$ is continuous and positive at every $p$, hence has a positive minimum. Use $R=1/A_{\rm fair}$ in the construction. Omit the entropy inequality in \eqref{slack} and both flooring operations. At each depth interpret a real count as the sum over the indicated input words of the conditional probabilities, given the individual input word, of having assigned that output already. For this interpretation use an infinite biased tape even when some paths stop before that depth. Conditioning on a word of fixed length leaves the law of the independent fair tape unchanged.

At a new level, a prior weight for an input prefix contributes unchanged to every descendant. Dividing the resulting sums by the number of words of the new type therefore takes exactly the hypergeometric average used above. For a given type let $U$ be the sum of the undecided probabilities over its words, and $d_y$ the desired increase in count for each output word $y$. The estimates prove $d_y\ge0$ and $\sum_y d_y\le U$. If $U>0$, every still undecided path of this type uses fresh fair bits to choose $y$ with probability $d_y/U$, leaving the remaining probability undecided. The increment summed over the type is exactly $d_y$, regardless of how the undecided mass varied among individual words. If $U=0$ no choice is required. A finite categorical law with specified real probabilities can be sampled by locating a uniform binary fraction among its cumulative intervals, almost surely after finitely many fair bits. This uses the unrestricted decision-tree convention.

Thus the entire proof applies with fractional counts. The entropy gap entered only to control initial rounding loss, which now vanishes. All waiting-time estimates continue to hold for the number of biased tosses.

\section{Affine targets and entropy recycling}
\begin{theorem}
For every affine $f$ on the full unit interval taking values in $[0,1]$, with $0<f<1$ in the interior, deterministic simulations attain expected cost per output arbitrarily close to $H(f(p))/H(p)$ uniformly on $I$.
\end{theorem}
\begin{proof}
The recycling idea for $p/2$ is discussed by Occil \cite{Supp}, who credits Peres. The type-class fair-bit extraction used below is the classical method of Elias \cite{Elias}; Peres \cite{Peres} gives an alternative entropy-optimal extraction procedure. Use bits as entropy units throughout this proof. By input reflection take $f(p)=sp+c$, $s,c,1-s-c\ge0$. Generate an independent label $Z$ with probabilities $s,c,1-s-c$ for copying an input bit, emitting one, or emitting zero. Write $Y$ for the output. The map from an input bit to the output is a fixed binary stochastic channel, so the data-processing inequality gives $D(f(p)\Vert f(q))\le D(p\Vert q)$; more precisely, revealing the independent label as well gives the bound $sD(p\Vert q)$. By concavity $H(f(p))\ge sH(p)$, so $R(p)=H(p)/H(f(p))$. We have
\[
 H(Z\mid Y)=H(Z)+sH(p)-H(f(p)),\qquad H(f(p))\ge sH(p).
\]
Use batches of $m$ labels. Fair bits produce the label vector exactly with expected cost at most $mH(Z)+4$ and second moment $O(m^2+1)$ by the interval algorithm. Indeed partition the unit interval by word probabilities and stop when the dyadic cell lies inside its assigned interval. Conditional on a word of probability $w$ the probability of needing more than $l$ bits is at most $\min(1,2^{1-l}/w)$. The smallest positive $w$ is at least exponential in $-m$.

After emitting a batch, condition on $Y^m$ and the joint counts of $(Z,Y)$. The possible label strings are equiprobable. A uniform index among $N$ choices yields a random length of conditionally uniform fair bits with expected length at least $\log_2 N-3$ by splitting into the powers of two in the binary expansion of $N$ and recording the index within the selected group. The loss bound follows by summing the geometric series for the distance below $\lfloor\log_2 N\rfloor$. The bits are independent of the output and counts conditional on their length. Since the counts have entropy $O(\log(m+1))$, the mean recovered length $L$ is at least $mH(Z\mid Y)-O(\log(m+1))$.

Use these bits for the next batch, discarding unused bits and filling any shortfall with fresh fair bits extracted from further input tosses. Conditional on previous outputs and the available length, the next fair stream is unbiased and independent. To see the induction, assume that the incoming bits are uniform given the earlier output history and their length. After filling them with fresh fair bits as needed, the new label sequence has its original product law conditional on that history and length. Copies of the input use fresh tosses after the labels have been chosen. Thus the equiprobability argument for recovery holds also conditional on the earlier output history, proving the induction step. Consequently each output batch has the correct conditional product law. Let $D_m$ be the fair-bit demand of the next batch. To see that the expected shortfall is at most
\[
 m(H(f(p))-sH(p))+O(\sqrt m+\log(m+1)),
\]
one can use the following concentration estimates. Conditional on a label string, the fair-bit demand is at least its self-information and exceeds it by a bounded amount in expectation by the interval argument. The self-information is a sum of $m$ bounded independent terms. For recovery, the conditional self-information of $Z^m$ given $Y^m$ equals $\log_2 N$ plus the conditional self-information of the joint counts. The latter has expectation $O(\log(m+1))$. The former full conditional self-information is a sum of $m$ uniformly bounded independent terms on the support, since $I$ is compact interior and the label law fixed. Hence both $D_m$ and $L$ have expected absolute deviations from their respective entropy targets bounded by $O(\sqrt m+\log(m+1))$. Apply the Lipschitz property of the positive part to $(D_m-L)_+$.

Finally, to supply any shortfall of $d$ bits use fresh groups of $l=\lceil\sqrt m\rceil$ input bits. Conditional on their head count apply the same uniform-index extraction. The mean yield is at least $lH(p)-O(\log(l+1))$. The bits are fair conditional on all the yields. One may pre-generate the infinite yield sequence independently of the fair stream, so the shortfall is independent of these yields. For large $l$ the probability of a nonzero yield is uniformly positive, by the mean bound and the upper bound $l$ on yields. The number of groups to reach a fixed $d$ has finite mean by comparison with the time to obtain $d$ nonzero yields. By the overshoot bound $l$ and Wald's identity the expected toss cost is at most $l(d+l)/(lH(p)-O(\log(l+1)))$. Including $ms$ direct copies per batch, the expected cost per output is at most $H(f(p))/H(p)+o(1)$ uniformly, apart from the initial batch. Running $m$ batches absorbs that initial $O(m)$ overhead. Repeating independent runs gives the asserted approximation.
\end{proof}

\section{Discussion and open questions}
The two sharp formulas have different proven regularity ranges: $C^2$ for the deterministic stream rate, real analyticity for the expected cost of exact prescribed blocks. Whether the latter can be attained under weaker regularity, and whether the stream result can be extended to all continuous targets for which the proposed rate is positive, remain natural questions. No assertion is made at the endpoints $0,1$ or for noncompact domains. The relative entropy term depends on the entire parameter interval, as the power example illustrates. For arbitrary targets the maximizer need not be the diagonal; the distinction between a local Fisher-information constraint and a global two-parameter constraint is essential.

Other questions include effective and efficient implementations under explicit analytic or smoothness data, nonasymptotic overheads, output-delay bounds, and extensions to multi-parameter finite-alphabet experiments. Such extensions require further work; they do not follow solely from the binary type-class construction.

\paragraph{AI disclosure.} This work was developed and reviewed with assistance from OpenAI ChatGPT and other AI-assisted research tools. The mathematical arguments and references are supplied for scrutiny; the computational checks in the companion repository are consistency checks rather than formal verification. Independent review is pending.

\end{document}